\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=24mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The exact entropy constant for adjacent transpositions on sufficiently long paths}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\proj}{proj}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathcal R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ks}{\kappa_{\mathrm{perm}}}
\newcommand{\ko}{\kappa_{\mathrm{one}}}
\newcommand{\dd}{\mathrm d}

\allowdisplaybreaks[1]
\title{The exact entropy constant for adjacent\\
transpositions on sufficiently long paths}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
At rate one each edge of an $n$-site path puts its two labels in
uniformly random order. Does tracking a single label give the sharp
entropy factorization inequality for the entire permutation? We answer this question
of Bristiel and Caputo affirmatively for all sufficiently large $n$.
Both entropy constants equal $1-\cos(\pi/n)$. Our proof gives no
numerical threshold for $n$.

We reveal the two endpoint labels, then the endpoints of the remaining
path, and so on. With $m\ge4$ labels left, updating both outer edges
averages over the four corners of a rectangle formed by drawing four
labels without replacement. The first cosine mode of the path specifies
the exponents $p$ for which we need this average to contract $L^p$ to
$L^{2p-1}$. For large $m$ we prove contraction over the required range
and show that the supremum of admissible $p>1$ is $(1/4+o(1))m^2$.
For fixed $m\ge4$ we combine strictness away from constants with a
fourth-order expansion at the constants to cover the short interval
needed near the center of a sufficiently long path.
\end{abstract}

\section{Entropy on a path}

Place $n$ distinct labels on a path. Each edge rings at rate one,
and a fair coin decides whether to exchange its two labels. A single
label performs a random walk with jump rate $1/2$ across each incident
edge. Any entropy inequality for the shuffle must hold in particular
for functions of the position of that label. How much can the optimal
constant decrease when the test function can see the whole permutation?

Bristiel and Caputo \cite[Section~1.4]{BC} asked when the two constants
agree and suggested paths and rectangular boxes. Their mean-field
example already exhibits a strict decrease \cite[Remark~1.10]{BC}.
Even the $2\times2$ square gives a strict decrease
\cite[Theorem~1]{companion}. We show that on every sufficiently long
path there is no decrease at all.

Let $[n]=\{1,\ldots,n\}$ with $n\ge2$, and let $\nu$ and $\mu$ be
uniform on $[n]$ and $S_n$, respectively. Write $\sigma(i)$ for the label
at site $i$, and $\sigma^i$ for the result of interchanging the labels at
$i$ and $i+1$. Use natural logarithms, $\Phi(x)=x\log x$ for $x>0$,
$\Phi(0)=0$, and
\[
 \Ent_\rho(f)=\rho[\Phi(f)]-\Phi(\rho[f]),\qquad
 \psi(x,y)=\tfrac12(\Phi(x)+\Phi(y))-\Phi((x+y)/2).
\]
For nonnegative functions on the respective spaces put
\[
 \B_n(g)=\frac2n\sum_{i=1}^{n-1}\psi(g(i),g(i+1)),\qquad
 \D_i(f)=\mu[\psi(f(\sigma),f(\sigma^i))].
\]
Define $\ko(n)$ and $\ks(n)$ to be the largest constants such that
\[
 \ko(n)\Ent_\nu(g)\le\B_n(g),\qquad
 \ks(n)\Ent_\mu(f)\le\sum_{i=1}^{n-1}\D_i(f)
\]
for every $g\ge0$ and every $f\ge0$, respectively. These are
$\kappa[\alpha]$ and $\kappa[\alpha,S_n]$ in \cite[(1.5), (1.15)]{BC},
with block rate $\alpha_{\{i,i+1\}}=1$ and all other rates zero.
The corresponding one-particle jump rate across each incident edge is
$1/2$.

\begin{theorem}\label{thm:main}
There exists an absolute integer $N$ such that for every $n\ge N$,
\[
 \ks(n)=\ko(n)=1-\cos(\pi/n).
\]
\end{theorem}

The one-particle formula holds for every $n\ge2$
\cite[Theorem~2]{companion}. Here we give a self-contained proof
for $n\ge N$. Testing on one label and linearizing at a constant
gives $\ks(n)\le\ko(n)\le 1-\cos(\pi/n)$. The task is to prove
the matching lower bound for $\ks(n)$. Whether equality holds at
every length remains open here. Appendix~\ref{sec:weighted} treats
a family of symmetric edge rates with the same length threshold.

\subsection*{A four-label inequality}

Suppose that $m\ge4$ sites remain after revealing the same number
of labels at each end. Write the remaining labels in path order as
$i,k,\ldots,l,j$. If we update each of the two outer edges once,
the new endpoints are uniform on $\{i,k\}\times\{j,l\}$. Thus a
function of the endpoint labels is averaged over a rectangle.

Relabel the remaining labels by $[m]$ and sample $(i,k,j,l)$ uniformly among ordered quadruples of
distinct labels in $[m]$. An array $h$ is defined on the ordered pairs
$(i,j)$ with $i\ne j$. No symmetry is imposed. Form the ordered pair of
sets $\mathcal U=(\{i,k\},\{j,l\})$ and the average
\[
 Th(\mathcal U)=\frac{h_{ij}+h_{il}+h_{kj}+h_{kl}}4
              =\E[h_{ij}\mid\mathcal U].
\]
Here and throughout, all norms are for probability measures. Unless
otherwise specified the measure is uniform on the indicated objects,
and distinct indices in a common sample are drawn without replacement.
The dependence of $T$ on $m$ is implicit. Write
\[
 p_0(m)=\frac{m-1}2,\qquad
 p_1(m)=\frac1{2-2\cos(\pi/m)}.
\]

\begin{theorem}\label{thm:rect}
Consider the inequality
\begin{equation}\label{eq:hc}
 \|Th\|_{2p-1}\le \|h\|_p\qquad (h\ge0).
\end{equation}
\begin{enumerate}
\item For each $m\ge4$ there exists $\eta_m>0$ such that
\eqref{eq:hc} holds for $p_0(m)\le p\le p_0(m)+\eta_m$.
\item For every $0<\epsilon<1/4$, for all sufficiently large $m$
depending only on $\epsilon$, \eqref{eq:hc} holds throughout
$p_0(m)\le p\le (1/4-\epsilon)m^2$.
\item For every $\epsilon>0$, for all sufficiently large $m$ depending
only on $\epsilon$, \eqref{eq:hc} fails at every $p\ge(1/4+\epsilon)m^2$.
\end{enumerate}
\end{theorem}

In particular the supremum of admissible $p>1$ is $(1/4+o(1))m^2$.
This conclusion makes no assumption about connectedness of the set
of admissible exponents.

Section~\ref{sec:path} compares the relative entropy of the endpoint pair
with that of the next pair, conditional on the endpoints. To make
these comparisons sum to the sharp path inequality we choose the
exponent at each step using the first cosine mode of the original
path. The resulting exponent $p_{m,n}$ lies between $p_0(m)$ and
$p_1(m)$. For large $m$, part~2 covers this entire interval since
$p_1(m)/m^2\to1/\pi^2<1/4$. For each of the finitely many smaller
$m\ge4$, $p_{m,n}$ approaches $p_0(m)$ as $n$ grows. Here part~1
suffices, even though it gives no uniform lower bound on $\eta_m$.

Sections~\ref{sec:base} and~\ref{sec:local} prove the first assertion.
Strictness at $p_0(m)$ controls arrays away from constants. At constants
the quadratic form vanishes on the entire space of differences
$a_i-a_j$, so we minimize the fourth-order term over transverse
perturbations. The sign change of the same fourth-order expression
gives the third assertion. Sections~\ref{sec:ext}--\ref{sec:end} prove the second
assertion. A hypothetical sequence of extremizers, after a change of
powers, must approach a product of row and column factors. The squared determinant measures the error in this approximation.
For products the determinant vanishes. To obtain the constant~$1/4$
we retain fourth-order remainders from both averages, within rows
and between rows.

\section{From rectangle averages to adjacent transpositions}\label{sec:path}

\subsection{Entropy and products of test functions}

For a probability $P$ and a reference probability $P_0$ on a finite
space, with $P\ll P_0$, let $D(P\Vert P_0)=\E_P\log(\dd P/\dd P_0)$,
where terms of zero mass contribute zero. Write $D_X$ for the relative
entropy of the law of $X$ under $P$ with respect to its law under $P_0$,
and $D_{Y\mid X}=D_{XY}-D_X$. Factoring the joint probabilities gives
the chain rule, so $D_{Y\mid X}$ is the $P$-average of the corresponding
conditional relative entropies. With a conditional reference uniform on
$r$ possibilities this is $\log r$ minus the conditional Shannon entropy.
In particular, further conditioning increases this deficit on average
whenever the reference remains uniform on the same possibilities.
This follows from concavity of Shannon entropy.

We record two forms of entropy duality. Jensen's inequality gives
\begin{equation}\label{eq:var}
 D(P\Vert P_0)=\sup_{g>0}
    \{\E_P\log g-\log\E_0 g\},
\end{equation}
where $\E_0$ denotes expectation under $P_0$. For equality in the limit
take $g=\dd P/\dd P_0+\varepsilon$ and let $\varepsilon$ decrease to
zero. Consequently, for $a,b>0$ the inequality
\begin{equation}\label{eq:dual}
 \E_0[f(X)^a g(Y)^b]\le(\E_0 f(X))^a(\E_0 g(Y))^b
 \qquad(f,g\ge0)
\end{equation}
is equivalent to $aD_X+bD_Y\le D(P\Vert P_0)$ for every $P$.
Indeed, insert the product in \eqref{eq:var} and optimize separately
to obtain the entropy inequality. Conversely, tilt $P_0$ by the product
divided by its mean and use \eqref{eq:var} on the marginals. If the
mean is zero the assertion is immediate. Logarithms of factors vanishing
off the support of the tilted law are interpreted by approximation.

In the rectangle take $(a,b,c,d)$ uniform under $P_0$, all distinct,
and identify $(i,k,j,l)=(a,b,d,c)$. Thus the distinguished corner is
$(a,d)$ and $\mathcal U=(\{a,b\},\{c,d\})$. Under any law $P$ write
$\delta=D_{abcd}-D_{\mathcal U}$. This is the joint deficit of the
two orientations relative to two independent fair coins conditional on
$\mathcal U$. With $q=2p-1$, H\"older duality turns \eqref{eq:hc} into
\eqref{eq:dual} for $X=(a,d)$, $Y=\mathcal U$ and powers $1/p,(q-1)/q$.
Indeed one tests $Th$ against $g^{(q-1)/q}$ and takes $f=h^p$.
Equivalently,
\[
 \frac1p D_{ad}+\frac{q-1}{q}D_{\mathcal U}\le D_{abcd}.
\]
Using $D_{abcd}=D_{ad}+D_{bc\mid ad}$, this reads
\begin{equation}\label{eq:orientation}
 D_{ad}\le 2p\,\delta+\frac p{p-1}D_{bc\mid ad}.
\end{equation}

\subsection{One orientation and the central sites}

\begin{lemma}\label{lem:one}
Let $(A,B)$ be a distinct ordered pair from $k\ge2$ labels, with
arbitrary law and uniform reference. Put $S=\{A,B\}$ and
$\delta_S=D_{AB}-D_S$. Then
\begin{equation}\label{eq:one}
 D_A-D_{B\mid A}\le(k-1)\delta_S .
\end{equation}
For $k>2$ the inequality is strict if $A$ is nonuniform.
\end{lemma}

\begin{proof}
For positive $x,y$ let $2u=\log(x/y)$. If $L$ is the average of $k$
independent fair signs, then $|L|\le1$ and $\E L^2=1/k$. The even
power series of $\cosh$ gives
\[
 \frac1{xy}\left(\frac{x^{2/k}+y^{2/k}}2\right)^k
  =\cosh(2u/k)^k=\E\cosh(2uL)
  \le1+\frac{\cosh(2u)-1}{k}.
\]
Thus the power on the left before division is at most
$xy+(x-y)^2/(2k)$. For $k>2$ and $x\ne y$ this is strict since
$\E L^4<\E L^2$. The bound extends to nonnegative $x,y$, with the same
strictness since $2^{-k}<1/(2k)$ for $k>2$.

Average over uniform unordered pairs of entries of a vector $x$.
The right side averages to $(\E_0 x_A)^2$ by
$\sum_{i<j}(x_i-x_j)^2=k\sum_i x_i^2-(\sum_i x_i)^2$.
Conditioning on $S$ and applying H\"older gives
\[
 \E_0[x_A^{2/k}y_S^{(k-1)/k}]
 \le(\E_0 x_A)^{2/k}(\E_0 y_S)^{(k-1)/k}.
\]
Duality gives $2D_A+(k-1)D_S\le kD_{AB}$, which is \eqref{eq:one}.
For strictness take the two marginal densities for $x,y$. If $x$
is nonconstant the product is positive on the support of $P$ and has
reference mean strictly less than one. The logarithm of this mean in
\eqref{eq:var} then gives a strict improvement.
\end{proof}

For $f\not\equiv0$ normalize $\mu[f]=1$ and set $P=f\mu$. Both sides
of the target inequality are homogeneous of degree one. Each
$\D_i(f)$ is the mean deficit of the orientation at $i,i+1$ given
all other labels. Indeed an orbit with density values $x,y$ has
$P$-mass $(x+y)/n!$, and this times its conditional deficit equals
$2\psi(x,y)/n!$. A zero-mass orbit contributes zero.

To handle the last sites of the path we first reveal one label at a
time from the left. Write $B_i$ for the deficit at site $i$ conditional
on the preceding labels, averaged under $P$. Thus $B_n=0$ and
$\sum B_i=\Ent_\mu(f)$. Given the first $i-1$ labels, apply
Lemma~\ref{lem:one} to sites $i,i+1$ with $k=n-i+1$. Conditioning the
orientation on the remaining suffix as well can only increase its mean
deficit. Hence $B_i-B_{i+1}\le(n-i)\D_i(f)$. Multiply by $i$ and sum to
get
\begin{equation}\label{eq:weighted}
 \Ent_\mu(f)\le\sum_{i=1}^{n-1}i(n-i)\D_i(f).
\end{equation}
The companion manuscript \cite{companion} also treats
\eqref{eq:weighted}. Here we use only its small cases. For two sites
the whole deficit equals the sole edge
energy, and for three sites it is bounded by twice the sum of the two
edge energies. These statements also apply conditionally with the
remaining labels uniformly permuted under the reference law.

\subsection{Revealing both endpoints}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:rect}]
Set $\lambda=1-\cos(\pi/n)$, $u_j=\cos((j-\tfrac12)\pi/n)$
and $\Delta_j=u_j-u_{j+1}$. With $u_0=u_1$ and $u_{n+1}=u_n$,
\begin{equation}\label{eq:cos}
 \Delta_j-\Delta_{j-1}=2\lambda u_j\qquad(1\le j\le n).
\end{equation}
For each $j=1,\ldots,L=\lfloor n/2\rfloor$, reveal the two labels at
$j,n+1-j$ after the pairs farther out have been revealed. Let $A_j$ be
the average conditional relative entropy of this ordered pair, with
respect to a uniform ordered pair of distinct remaining labels.
Since any final singleton is determined,
$\sum_{j=1}^L A_j=\Ent_\mu(f)$.

At stage $j<L$ let $m=n+2-2j\ge4$. Given the already revealed labels,
call those at $j,j+1,n-j,n+1-j$ respectively $a,b,c,d$.
The conditional reference law of these four labels is uniform.
In \eqref{eq:orientation} the terms $D_{ad}$ and $D_{bc\mid ad}$
average to $A_j$ and $A_{j+1}$. To bound $\delta$, expose the left
orientation given the two unordered pairs, then the right orientation
given both pairs and the left orientation. Conditioning each orientation
also on all labels outside its own edge increases its mean deficit.
Thus the average of $\delta$ is at most $\D_j(f)+\D_{n-j}(f)$.

After division by $2p$, the coefficients of the successive
deficits in \eqref{eq:orientation}, with the second moved to the
left, are $1/(2p)$ and $-1/(2(p-1))$. We want them proportional
to $1/u_j$ and $-1/u_{j+1}$, respectively, so that summation
will produce the difference in \eqref{eq:cos}. This forces
\begin{equation}\label{eq:exponents}
 p=p_{m,n}=\frac{u_j}{\Delta_j}
 =\frac{\sin((m-1)x)}{\sin((m-1)x)-\sin((m-3)x)},
 \qquad x=\frac{\pi}{2n}.
\end{equation}
This is greater than one and $p-1=u_{j+1}/\Delta_j$.
To check the range, the ratio $\sin((m-3)x)/\sin((m-1)x)$ is increasing
for $0<x\le\pi/(2m)$, by logarithmic differentiation since $z\cot z$
is decreasing on $(0,\pi/2)$. At the two ends its limiting values are
$(m-3)/(m-1)$ and $\cos(3\pi/(2m))/\cos(\pi/(2m))=2\cos(\pi/m)-1$.
Thus $p_0(m)\le p_{m,n}\le p_1(m)$, with $p_{m,n}\to p_0(m)$
for each fixed $m$ as $n\to\infty$.

Fix $0<\epsilon<1/4-1/\pi^2$. Since $p_1(m)/m^2\to1/\pi^2$,
part~2 of Theorem~\ref{thm:rect} gives
\eqref{eq:hc} for every required exponent with $m$ sufficiently large,
uniformly in $n\ge m$. For each of the finitely many smaller $m\ge4$,
part~1 gives \eqref{eq:hc} for all $n$ above a threshold
depending on $m$. Taking the maximum of these thresholds and the cutoff
for large $m$ gives a single $N$. For $n\ge N$, dividing
\eqref{eq:orientation} by $2p$ and averaging now gives
\begin{equation}\label{eq:tel}
 \D_j(f)+\D_{n-j}(f)
 \ge\frac{\Delta_j}{2u_j} A_j-
       \frac{\Delta_j}{2u_{j+1}} A_{j+1}\qquad(j<L).
\end{equation}

If $n=2L$, the remaining energy is $\D_L(f)=A_L$ and $u_{L+1}=-u_L$.
If $n=2L+1$, the remaining energy is $\D_L(f)+\D_{n-L}(f)\ge A_L/2$
by \eqref{eq:weighted}, since the middle label is determined by the
last pair and the earlier pairs. Here $u_{L+1}=0$. Either way the
remaining energy is at least $\Delta_L A_L/(2u_L)$. Adding this to
\eqref{eq:tel} counts every edge once, and the coefficient of $A_j$ is
$(\Delta_j-\Delta_{j-1})/(2u_j)=\lambda$ by \eqref{eq:cos}. This proves
the permutation lower bound. Homogeneity removes normalization,
and $f=0$ is immediate.

Finally $f(\sigma)=g(\sigma^{-1}(1))$ preserves the entropy, and
$\D_i(f)=(2/n)\psi(g(i),g(i+1))$ since the tracked label is at each
endpoint with probability $1/n$. Hence $\ks(n)\le\ko(n)$. For
$g(j)=1+\varepsilon u_j$ the vector $u$ has mean zero, and the
second-order terms in $\Ent_\nu(g)$ and
$\psi(g(i),g(i+1))$ are $\varepsilon^2\sum_j u_j^2/(2n)$ and
$\varepsilon^2\Delta_i^2/8$, respectively. By \eqref{eq:cos},
\[
 \ko(n)\le\lim_{\varepsilon\to0}\frac{\B_n(g)}{\Ent_\nu(g)}
 =\frac{\sum_{i<n}\Delta_i^2}{2\sum_{j\le n}u_j^2}=\lambda,
\]
where the last equality follows by multiplying by $u_j$ and summing
by parts. This proves the theorem.
\end{proof}

\section{Strictness at the initial exponent}\label{sec:base}

The first ingredient for fixed $m$ is a bound for the two marginals
of a sample without replacement.

\begin{lemma}\label{lem:marg}
For any law of a distinct ordered pair $(X,Y)$ from $k\ge2$ labels,
relative to the uniform reference,
\begin{equation}\label{eq:marg}
 D_X+D_Y\le \frac{k}{k-1}D_{XY}.
\end{equation}
For $k>2$ equality requires the uniform joint law.
\end{lemma}

\begin{proof}
Write $r=k/(k-1)$ and $Sz(i)=\sum_{j\ne i}z_j/(k-1)$. We claim
$\|Sz\|_k\le\|z\|_r$ for $z\ge0$, strictly for nonconstant $z$ if
$k>2$. For $k=2$ this is immediate. Otherwise normalize
$\sum_i z_i=1$. The claim becomes
\[
 \sum_i(1-z_i)^k\le F\left(\sum_i z_i^r\right),\qquad
 F(s)=(k-1)^k k^{2-k}s^{k-1}.
\]
At $s_0=k(1/k)^r$ use the tangent line to the convex function $F$.
The ratio of the second derivatives of $(1-z)^k$ and $z^r$ is
\[
 \frac{k(k-1)}{r(r-1)}(1-z)^{k-2}z^{2-r}.
\]
Its unique maximum on $[0,1]$ is at $z=1/k$ and equals $F'(s_0)$.
Thus $(1-z)^k-F'(s_0)z^r$ is strictly concave. Jensen's inequality
and equality at the uniform vector give the claimed tangent bound.

Taking the inner product of $S(f^{1/r})$ with $g^{1/r}$ and applying
H\"older gives \eqref{eq:dual} with both powers $1/r$, hence
\eqref{eq:marg}. As in Lemma~\ref{lem:one}, using marginal densities
gives strictness whenever the first marginal is nonuniform and $k>2$.
The coordinates can be interchanged. If both marginals are uniform,
equality requires $D_{XY}=0$.
\end{proof}

\begin{proposition}\label{prop:strict}
For each $m\ge4$ inequality \eqref{eq:hc} holds at $p=p_0(m)$, with
equality only for constant arrays.
\end{proposition}

\begin{proof}
Return to $(a,b,c,d)$ and $\mathcal U$ from Section~\ref{sec:path}.
Let
\[
 \delta_L=D_{ab}-D_{\{a,b\}},\qquad
 \delta_R=D_{acd}-D_{a,\{c,d\}}.
\]
Revealing the two orientations in order shows
$\delta_L+\delta_R\le\delta$. Indeed the first step conditions on
both unordered pairs and the second also knows $a$, so each step
conditions on at least the information used to define its displayed
deficit. Lemma~\ref{lem:one} gives
\[
 D_a\le D_{b\mid a}+(m-1)\delta_L,\qquad
 D_{d\mid a}\le D_{c\mid ad}+(m-2)\delta_R.
\]
The second application fixes $a$ first. Now apply
Lemma~\ref{lem:marg} to $(b,d)$ given $a$ and to $(b,c)$ given $a,d$,
respectively on $m-1$ and $m-2$ labels. This gives
\begin{align*}
 D_{ad}
 &\le (m-1)\delta_L+D_{b\mid a}+D_{d\mid a}\\
 &\le (m-1)\delta_L+
      \frac{m-1}{m-2}(D_{d\mid a}+D_{b\mid ad})\\
 &\le (m-1)\delta+\frac{m-1}{m-2}(D_{c\mid ad}+D_{b\mid ad})\\
 &\le (m-1)\delta+\frac{m-1}{m-3}D_{bc\mid ad}.
\end{align*}
This is \eqref{eq:orientation} at $p_0(m)$.

For equality, $(b,d)$ given $a$ must be uniform since $m-1>2$.
In particular $D_{d\mid a}=D_{b\mid ad}=D_{b\mid a}=0$.
Equality in the estimate for $D_{d\mid a}$ then gives
$D_{c\mid ad}=\delta_R=0$. Equality in the last step forces
$D_{bc\mid ad}=0$, even for $m=4$. Equality in the first step requires
$a$ uniform by Lemma~\ref{lem:one}. Thus the entire quadruple is
uniform.

To transfer strictness back to the norm inequality, suppose
$\|h\|_p=\|Th\|_q=1$, with $p=p_0(m)$ and $q=2p-1$. Put
$g=(Th)^{q-1}$. Then $\E_0 g^{q/(q-1)}=1$ and
$\E_0[h(a,d)g(\mathcal U)]=1$. For the law with this product as
density, \eqref{eq:var} yields
\[
 D_{abcd}=\E_P\log h(a,d)+\E_P\log g(\mathcal U)
    \le D_{ad}/p+(q-1)D_{\mathcal U}/q .
\]
The preceding strictness forces this law to be uniform, and both
marginal bounds are equalities. In particular
$\E_0\log h=(\log\E_0 h^p)/p$, so strict concavity of the logarithm
forces $h$ constant. The zero array is already constant.
\end{proof}

\section{The fourth-order term at a constant}\label{sec:local}

For fixed $m$, normalize nonzero arrays to have mean one.
Compactness and Proposition~\ref{prop:strict} will allow us to vary
$p$ away from $p_0(m)$ once we control arrays near $1$. The quadratic
term of the norm comparison vanishes in some directions for every
$p$. The fourth-order term will give both the local estimate we need
and an obstruction at large $p$.

\subsection{Decomposition of the ordered-pair space}

Given $(i,j)$, choose $(k,l)$ uniformly without replacement from the
unused labels. Define $P_1,P_2,P$ by averaging $h_{kj},h_{il},h_{kl}$,
respectively, conditional on $(i,j)$. These are self-adjoint operators.
The adjoint $T^*$ averages over the completions of a given corner, so
\[
 4T^*T=I+P_1+P_2+P,\qquad Z=I-2T^*T .
\]
The eigenvalues on five orthogonal spaces are as follows. The vectors
$a,b$ have mean zero, and the zero row sum spaces in the last two rows
are symmetric and antisymmetric, respectively.
\begin{equation}\label{eq:table}
\renewcommand{\arraystretch}{1.55}
\begin{array}{c|ccc}
 &P_1+P_2&P&Z\\ \hline
 1&2&1&-1\\
 a_i-a_j &1&0&0\\
 b_i+b_j &1-\frac2{m-2}&-\frac2{m-2}&\frac2{m-2}\\
 \text{sym., zero row sums}&-\frac2{m-2}&\frac2{(m-2)(m-3)}
   &\frac{m^2-3m-2}{2(m-2)(m-3)}\\
 \text{antisym., zero row sums}&-\frac2{m-2}&0&\frac m{2(m-2)}
\end{array}
\end{equation}
To verify the decomposition split by symmetry under transposition.
Orthogonality to the respective one-label spaces and to constants
is then equivalent to zero row sums. For a centered vector the sum over
unused labels is $-a_i-a_j$. For an array $G$ with zero row and column
sums, summing the subarray outside rows and columns $i,j$ leaves
$G_{ij}+G_{ji}$. These identities give the table directly.
In particular $Z$ is positive definite on the space $\mathcal B$
spanned by the last three rows.

\subsection{Minimizing over transverse directions}

Set $\alpha=p-1>0$, $q=2p-1$, $b=2\alpha-1$. We study
\[
 \mathcal L(h)=\frac{\log\|h\|_p-\log\|Th\|_q}{\alpha}
\]
at mean-one arrays $h=1+u+w$, where $u_{ij}=a_i-a_j$ and
$w\in\mathcal B$. The term quadratic in $w$ competes with the cubic term involving
$u^2w$ when $w$ has the size of $u^2$. We therefore first write
$h=1+\tau u+\tau^2 z$ with $z\in\mathcal B$. For any centered $v$,
the fourth-order Taylor polynomial of
$\log\|1+v\|_r/(r-1)$ at $v=0$ is
\[
 \tfrac12\E v^2+\tfrac{r-2}{6}\E v^3+
 \tfrac{(r-2)(r-3)}{24}\E v^4-
 \tfrac{r(r-1)}8(\E v^2)^2.
\]
The output polynomial enters with a factor two. The quadratic term
of $\mathcal L$ in $\tau$ vanishes since $Zu=0$. The cubic term
vanishes by the same identity and because $u,Tu$ change sign on
interchanging the two coordinates or the two sets. Since
$Tu=(u_{ij}+u_{kl})/2$,
\[
 T^*((Tu)^2)=(I+P)u^2/4,\qquad \E(Tu)^2=\E u^2/2 .
\]
Powers of arrays are entrywise. With $U=\E u^2$, $V=\E u^4$ and
$Y=\E(Tu)^4$, the coefficient of $\tau^4$ is therefore
\begin{align}
 &\tfrac12\ip{z}{Zz}-\tfrac14\ip{z}{(I+bP)u^2}
 +\frac{(\alpha-1)(\alpha-2)}{24}V
 -\frac{b(b-1)}{12}Y+\frac{\alpha^2}{8}U^2 .
 \label{eq:quart}
\end{align}
In particular the minimizer is
\begin{equation}\label{eq:star}
 w_*(u)=\tfrac14 (Z|_{\mathcal B})^{-1}\proj_{\mathcal B}(I+bP)u^2 .
\end{equation}

Let $d=\E a_i^2$ and $e=\E a_i^4$. By summing over all ordered pairs,
where the diagonal terms of $u$ vanish, one obtains
\[
 U=\frac{2md}{m-1},\qquad V=\frac{2m(e+3d^2)}{m-1}.
\]
The row means of $u^2$ are $m(a_i^2+d)/(m-1)$. Thus its projection on
the symmetric additive space is $m(a_i^2+a_j^2-2d)/(m-2)$, by matching
row means after removing the constant $U$. Denote the squared norm of
this projection by $B$ and that of the symmetric zero row sum component
by $C$. We have
\begin{align*}
 B&=\frac{2m^2(e-d^2)}{(m-1)(m-2)},\\
 C&=V-U^2-B
   =\frac{4m[(m^2-3m+3)d^2-(m-1)e]}{(m-2)(m-1)^2}.
\end{align*}
Denote by $P_J,Z_J$ the eigenvalues on these two spaces, $J=B,C$.
Expanding $(u_{ij}+u_{kl})^4/16$, the odd mixed terms vanish by
swapping the labels in one pair. The mixed second moments are
$\ip{u^2}{Pu^2}=U^2+P_BB+P_CC$. Thus
\[
 Y=\frac V8+\frac38(U^2+P_BB+P_CC).
\]
Completing the square in \eqref{eq:quart} subtracts
$\sum_{J=B,C}(1+bP_J)^2 J/(32Z_J)$ from its terms independent of $z$.
Substituting $V=U^2+B+C$ and the formula for $Y$ gives the minimum
\begin{equation}\label{eq:min}
 F(e)=\frac{\alpha U^2}8+
 \frac1{32}\sum_{J=B,C}(1+bP_J)
   \left(1-b-\frac{1+bP_J}{Z_J}\right)J .
\end{equation}
Here $d$ is held fixed, so $F$ is affine in $e$. The inequalities
$B,C\ge0$ imply $d^2\le e\le e_*=(m^2-3m+3)d^2/(m-1)$.
At $e=d^2$ only the $C$ summand remains, with the two factors
\[
 \frac{(m-1)(m-4)+4\alpha}{(m-2)(m-3)},\qquad
 \frac{2[2(m-3)-\alpha(m-1)(m-2)]}{m^2-3m-2}.
\]
At $e=e_*$ the $B$ summand has factors $(m-4\alpha)/(m-2)$ and
$(4-m)/2$. Substitution gives
\begin{align}
 F(d^2)&=
 \frac{d^2m[\alpha(m^3-3m^2-10m+32)-4\alpha^2(m-2)+2(m-3)(m-4)]}
 {4(m-3)(m-1)(m^2-3m-2)},\label{eq:low}\\
 F(e_*)&=\frac{d^2m^3(4\alpha-m+4)}{32(m-1)^2}.\label{eq:high}
\end{align}

\subsection{Local positivity and compactness}

Suppose $p_0(m)\le p<m^2/8$ and $d>0$. Then
$4\alpha-m+4\ge m-2$ and
\[
 m^3-3m^2-10m+32-4\alpha(m-2)>(m-4)(m^2-12)/2\ge0.
\]
Thus both \eqref{eq:low} and \eqref{eq:high} are positive. On any
compact subinterval of this range the minimum is bounded below by a
positive constant times $\|u\|_2^4$, uniformly in $p$ for fixed $m$.

To justify the expansion for general $h=1+u+w$, keep terms through
weight four when $u$ has weight one and $w$ weight two. Their sum is
\[
 F(e)+\tfrac12\ip{w-w_*(u)}{Z(w-w_*(u))}.
\]
Since $\|w_*(u)\|_2=O(\|u\|_2^2)$, this controls
$\|u\|_2^4+\|w\|_2^2$ from below by a positive multiple. The discarded
cubic terms contain at least two factors of $w$, and the discarded
quartic terms at least one. In finite dimension the fifth derivatives
are uniformly bounded when all entries of $h$ belong to $[1/2,3/2]$
and $p$ ranges over the given compact interval. Using
$2\|u\|_2^2\|w\|_2\le\|u\|_2^4+\|w\|_2^2$ bounds the full error by
\[
 O\big((\|u\|_2+\|w\|_2)(\|u\|_2^4+\|w\|_2^2)\big).
\]
This proves strict positivity of $\mathcal L$ on a punctured
neighborhood of $1$, uniform on that interval.

As $m^2/8-p_0(m)=(m-2)^2/8>0$, take an interval of positive length
starting at $p_0(m)$. In the compact set of nonnegative mean-one
arrays outside the neighborhood, the norm difference is strictly
positive at $p_0(m)$ by Proposition~\ref{prop:strict}. Continuity
preserves that sign for all $p$ in a possibly shorter interval.
This proves the first assertion of Theorem~\ref{thm:rect}.

\subsection{An upper obstruction}

The formulas \eqref{eq:min}--\eqref{eq:high} hold for every $p>1$.
Fix $\epsilon>0$ and take $p\ge(1/4+\epsilon)m^2$. Choose the vector
$a$ to have equal numbers of $1$ and $-1$, with one extra zero when
$m$ is odd. Then $d=e=1+O(1/m)$. Uniformly over these exponents for
large $m$,
\[
 F(d^2)\le-c_\epsilon\alpha^2/m^2,\qquad
 |F(e_*)|=O(m\alpha).
\]
Indeed, dividing the bracket in \eqref{eq:low} by $\alpha^2m$ gives
$m^2/\alpha-4+O(1/m)$, bounded away from zero on the negative side.
The interpolation weight $(e-d^2)/(e_*-d^2)$ is $O(m^{-2})$, so the
contribution of $F(e_*)$ is $O(\alpha/m)=o(\alpha^2/m^2)$. Hence
$F(e)<0$. For each such $m,p$ take $\tau>0$ small enough that
$h=1+\tau u+\tau^2 w_*(u)$ is positive and
\[
 \mathcal L(h)=\tau^4 F(e)+O_{m,p}(\tau^5)<0.
\]
This proves the third assertion of Theorem~\ref{thm:rect}.

\section{Bounds on extremizers as the label set grows}\label{sec:ext}

The compactness argument in Section~\ref{sec:local} gives no
control of the interval as $m$ grows. For part~2 of
Theorem~\ref{thm:rect} we instead study maximizers of the norm
ratio. Our first step is to bound their entries after taking a power
that appears in the stationarity equation.
Fix $0<\epsilon<1/4$. Suppose that along a sequence $m\to\infty$
there are exponents $p_0(m)\le p\le(1/4-\epsilon)m^2$ for which
\eqref{eq:hc} fails. Write
\begin{equation}\label{eq:rates}
 q=2p-1,\qquad t=\frac1q\le\frac1{m-2},\qquad
 m^2t\ge\frac1{1/2-2\epsilon},\qquad
 s=\frac1{q-1}\le\frac1{m-3}.
\end{equation}
In the rest of the proof $c,C$ denote positive constants which may
change from line to line and are independent of $m,p$. We may pass to
subsequences without relabeling. All notation for moments and
coefficients in Section~\ref{sec:local} was local to that section.

Let $M_r$ denote the equal-weight power mean of order $r>0$ of either
two or four nonnegative numbers, and $M_0$ their geometric mean.
For a four-tuple $z=(a,b,c,d)$ put $G(z)=\sqrt{abcd}=M_0(z)^2$.

\begin{lemma}\label{lem:power}
For $z\in[0,B]^4$ and $s>0$,
\begin{equation}\label{eq:pm}
 0\le M_{2s}(z)^2-G(z)
 \le CsG(z)^{3/4}B^{1/2}+Ce^{-c/s}B^2 .
\end{equation}
\end{lemma}

\begin{proof}
The lower bound follows from the arithmetic-geometric mean inequality.
By homogeneity suppose $B=1$, first with $z_j=e^{-x_j}>0$,
$x_j\ge0$. Let $S=\sum_j x_j$. When $sS\le1/8$ use
$e^{-u}\le1-u+u^2/2$ for $u\ge0$ and $\log(1+v)\le v$ to get
\[
 \log M_{2s}(z)^2\le -S/2+sS^2/2.
\]
The difference from $G=e^{-S/2}$ is at most
$CsS^2 e^{-7S/16}\le CsG^{3/4}$. Otherwise at least one
$2sx_j>1/16$, so $M_{2s}^2\le((3+e^{-1/16})/4)^{1/s}$.
Continuity covers zero entries.
\end{proof}

\begin{lemma}\label{lem:bound}
For each member of the sequence one can choose a maximizing array
$h\ge0$ for $\|Th\|_q/\|h\|_p$ such that
\[
 Z=h^{p-1},\qquad \E Z=1,\qquad \|Z\|_\infty\le C.
\]
\end{lemma}

\begin{proof}
Existence follows by compactness on the norm sphere. Taking absolute
values cannot decrease the ratio, so a nonnegative maximizer is also
an unconstrained maximizer on all nonzero real arrays. Normalize by
$\E Z=1$. Both powers are greater than one, so differentiating the log
ratio, even at zero entries, gives
\begin{equation}\label{eq:stationary}
 Z\le LZ=T^*[(TZ^{2s})^{1/s}],\qquad
 L=\frac{\E(Th)^q}{\E h^p}>1 .
\end{equation}
In fact $\|Th\|_q>\|h\|_p\ge1$ and $q>p$. For each corner $(i,j)$
the right side is the conditional average of $M_{2s}^2$ over its
rectangle, evaluated on the four values of $Z$.

Let $M$ be the largest of all row and column means of $Z$, so
$1\le M\le m$. We first show $\|Z\|_\infty\le CM^2$.
Since $\|Z\|_\infty\le m(m-1)$, the entries of $Z'=Z+m^{-8}$
have logarithms of absolute value at most $C\log m$. For each
rectangle of entries of $Z'$ the Taylor expansion of
$\log(\frac14\sum_j e^{2s\log z_j})$ gives
\[
 M_{2s}(z)^2=G(z)\exp(O(s\log^2m))\le C G(z).
\]
By Cauchy--Schwarz, with $(i,j)$ fixed,
\[
 \E_{k,l}\sqrt{Z'_{il}Z'_{kj}Z'_{kl}}
 \le\sqrt{(\E_{k,l}Z'_{il}Z'_{kj})(\E_{k,l}Z'_{kl})}\le CM .
\]
Indeed, dropping exclusions in the nonnegative sums bounds the first
mean by $(m-1)^2(M+m^{-8})^2/((m-2)(m-3))$ and the second by
$m(m-1)(1+m^{-8})/((m-2)(m-3))$. At a maximizing corner,
\eqref{eq:stationary} thus gives
$\|Z\|_\infty\le CM\sqrt{\|Z\|_\infty+m^{-8}}$. This proves the
first bound since $\|Z\|_\infty\ge1$.

After transposition if necessary, take a row $i$ with mean $M$.
Now average over $j,k,l$ with $i$ fixed, using the original array $Z$.
The geometric mean of the two diagonal products is bounded by their
arithmetic mean. Interchanging $j,l$ preserves the law, so
\[
 \E_{j,k,l}G\le \E_{j,k,l}Z_{ij}Z_{kl}
 \le M\frac{(m-1)(m-M)}{(m-2)(m-3)} .
\]
Here for each $j$ the sum over $k,l$ excludes at least the entire
$i$th row of mass $(m-1)M$. Averaging \eqref{eq:stationary} in
this row and using \eqref{eq:pm} with $B=CM^2$ gives
\[
 M\le M\frac{(m-1)(m-M)}{(m-2)(m-3)}
       +\frac Cm M^{7/4}+Ce^{-cm}M^4 ,
\]
since $\E G^{3/4}\le(\E G)^{3/4}\le CM^{3/4}$.
Subtracting the first term leaves numerator
$M((m-1)M-4m+6)$ over $(m-2)(m-3)$. Since $M\le m$, it follows that
$M^2\le C(M+M^{7/4})$. This bounds $M$ and hence $\|Z\|_\infty$.
\end{proof}

To compare the output moment with a quadratic form, we want it
to be homogeneous of degree two in the new array. This determines
a second change of powers. Put
\[
 H=\frac{h^{q/2}}{\E h^{q/2}}=\frac{Z^{1+s}}{\E Z^{1+s}}.
\]
By Lemma~\ref{lem:bound} and Jensen, $\E H=1$ and $0\le H\le C$.
For the rest of the proof use
$z=(a,b,c,d)=(H_{ij},H_{il},H_{kj},H_{kl})$ in row order.
The strict failure of \eqref{eq:hc} becomes
\begin{equation}\label{eq:failure}
 F:=\E M_{2t}(z)^2>\|H\|_{1+t}^2 .
\end{equation}
Indeed, multiplying by $(\E h^{q/2})^2$ gives
$\E(Th)^q>(\E h^p)^{q/p}$. We will compare the two sides through a
quadratic expression for the four entries.

\section{A quadratic bound for a rectangle}\label{sec:quad}

\subsection{A scalar remainder}

For $0<t<1/2$ and $x,y\ge0$ write
\[
 B_t(x,y)=xy+\tfrac t2(x-y)^2,\qquad
 r_t(x,y)=\frac{B_t(x,y)-M_{2t}(x,y)^2}{t}.
\]
We will use both the sign and the size of $r_t$.

\begin{lemma}\label{lem:scalar}
We have $r_t\ge0$. On bounded nonnegative squares $r_t$ tends uniformly
as $t\downarrow0$ to
\begin{equation}\label{eq:rzero}
 r_0(x,y)=\tfrac12\big((x-y)^2-xy\log^2(x/y)\big)
 \ge\frac{(x-y)^4}{6(x+y)^2},
\end{equation}
with continuous boundary values. Moreover, as $t\to0$ and $x,y\to1$,
\begin{equation}\label{eq:rfour}
 r_t(x,y)=(1/24+o(1))(x-y)^4 .
\end{equation}
\end{lemma}

\begin{proof}
For $x\ge y>0$ put $x/y=e^{2u}$ and $\theta=2t$.
After division by $xy$ the desired nonnegativity is
$\cosh(\theta u)^{2/\theta}\le1+\theta\sinh^2u$.
Both sides start at one, and comparison of logarithmic derivatives
reduces to
\[
 \sinh(\theta u)\le \theta\sinh u\cosh((1-\theta)u).
\]
This follows by convexity of $\sinh$ on the positive half-line.
Continuity gives the claim for zero entries.

For positive $x,y$ expand
$M_{2t}(x,y)^2=xy\cosh(t\log(x/y))^{1/t}$ at $t=0$ to obtain
the expression for $r_0$. This expansion is locally uniform.
For sequences approaching either axis apply \eqref{eq:pm} to
$(x,x,y,y)$ with $s=t$ and $B=\max(x,y)$. Then
\[
 0\le \frac{M_{2t}(x,y)^2-xy}{t}
 \le C(xy)^{3/4}B^{1/2}+Ce^{-c/t}B^2/t .
\]
Thus the logarithmic term in $r_0$ has value zero at the axes, and
compactness gives uniform convergence.

For the bound in \eqref{eq:rzero} put $v=|x-y|/(x+y)$. The coefficient
of $v^{2k}$ in $\operatorname{arctanh}^2 v$ is
$k^{-1}\sum_{j=1}^k(2j-1)^{-1}$, by differentiating the series.
This is one for $k=1$ and at most $2/3$ thereafter. Hence
\[
 (1-v^2)\operatorname{arctanh}^2 v\le v^2-v^4/3,
\]
which gives \eqref{eq:rzero}. Finally, near $(t,x,y)=(0,1,1)$ the
logarithm of the hyperbolic cosine divided by $t$ has a real analytic
extension. So does $r_t$, since its numerator vanishes at $t=0$.
With the midpoint fixed the expansion is even in $x-y$, and the
constant and quadratic terms vanish because $M_{2t}^2$ agrees with
$xy+t(x-y)^2/2$ to second order. The fourth coefficient at $t=0$,
$x=y=1$ is $1/24$ from the preceding series. This proves
\eqref{eq:rfour}.
\end{proof}

\subsection{Two stages of averaging}

For $z=(a,b,c,d)$ in row order set
\[
 L_t=\tfrac12(ad+bc)+\tfrac t2(a-b)(c-d),\qquad
 Q_t(z)=\tfrac t2(B_t(a,b)+B_t(c,d))+(1-t)L_t.
\]
Let $A=M_{2t}(a,b)$, $B=M_{2t}(c,d)$ and
$A'=\sqrt{B_t(a,b)}$, $B'=\sqrt{B_t(c,d)}$. We have $L_t\ge0$ and
\[
 L_t^2-(A'B')^2=\tfrac{1-2t}{4}(ad-bc)^2 .
\]
Since $B_t$ is increasing in each coordinate, Lemma~\ref{lem:scalar}
gives
\begin{equation}\label{eq:two}
 Q_t(z)\ge B_t(A',B')\ge B_t(A,B)\ge M_{2t}(z)^2 .
\end{equation}
Indeed the first difference equals $(1-t)(L_t-A'B')$ and
$M_{2t}(A,B)=M_{2t}(z)$. In particular $Q_t(z)-B_t(A',B')\ge c_0(ad-bc)^2$ for an absolute
$c_0>0$ along the sequence for large $m$, since $t\to0$ and
$L_t+A'B'$ is bounded. If this sum vanishes then
$ad-bc=0$.

For our random rectangle write
\[
 Q=\E Q_t(z),\quad \Delta=H_{ij}H_{kl}-H_{il}H_{kj},\quad
 D=\E\Delta^2,\quad \Gamma=Q-F .
\]
Thus $\Gamma\ge c_0D$. We use this estimate first to determine the shape
of $H$. We retain $\Gamma$ itself in the final comparison, where the
other two differences in \eqref{eq:two} become essential.

\subsection{The quadratic form in terms of row and column means}

Denote the row and column means of $H$ by $R_i,C_i$ and put
\begin{equation}\label{eq:WV}
 \begin{gathered}
 W_i=(R_i+C_i)/2-1,\qquad V_i=(R_i-C_i)/2,\\
 X=\E W_i^2,\qquad Y=\E V_i^2,\qquad Z_4=\E V_i^4 .
 \end{gathered}
\end{equation}
Both vectors are centered. With $\alpha=(m-1)/(m-2)$,
$\beta=(m-1)/m$, the orthogonal decomposition by row and column
means is
\begin{equation}\label{eq:decomp}
 H_{ij}=1+\alpha(W_i+W_j)+\beta(V_i-V_j)+U_{ij}
       =1+A_i+B_j+U_{ij},
\end{equation}
where $A_i=\alpha W_i+\beta V_i$, $B_i=\alpha W_i-\beta V_i$, and
$U$ has zero row and column sums. This follows by averaging over
$j\ne i$ and over $i\ne j$. The two nonconstant additive components
have squared norms $2\alpha X,2\beta Y$.

One can realize $Q_t(z)$ by choosing a uniform corner of $z$ and
multiplying its entry by that of a second corner. Independently for
the row and the column, keep the index with probability $t$ and switch
it otherwise. Indeed the coefficients of a square, the product of two
neighbors and the product of two opposite corners are respectively
$t^2/4,t(1-t)/2,(1-t)^2/2$. Consequently
\[
 Q=\ip{H}{\big[t^2 I+t(1-t)(P_1+P_2)+(1-t)^2P\big]H}.
\]
On the symmetric and antisymmetric additive components the eigenvalues
by \eqref{eq:table} are $\lambda_+=(mt-2)/(m-2)$ and $t$.
On the zero row and column sum space the larger eigenvalue is
\[
 t^2-\frac{2t(1-t)}{m-2}+\frac{2(1-t)^2}{(m-2)(m-3)}
 =\frac{(mt)^2-2mt+2+O(1/m)}{m^2}.
\]
Since $mt\le1+o(1)$, we conclude
\begin{equation}\label{eq:Q}
 Q\le 1+2\alpha\lambda_+ X+2t\beta Y+
                   \frac{2+o(1)}{m^2}\|U\|_2^2 .
\end{equation}
All arrays here are uniformly bounded. Equations~\eqref{eq:failure}
and~\eqref{eq:Q} already give $c_0D\le\Gamma=O(1/m)$ since
$\|H\|_{1+t}\ge1$.

\begin{lemma}\label{lem:residual}
Along the sequence of putative counterexamples,
\begin{equation}\label{eq:U}
 \|U\|_2^2=O((X+Y)^2+D).
\end{equation}
\end{lemma}

\begin{proof}
If this estimate fails, pass to a subsequence on which
$X+Y\to0$, as $\|U\|_2$ is bounded. Given $(i,j)$ the conditional
mean of $\Delta$ satisfies
\begin{equation}\label{eq:cond}
 \E[\Delta\mid i,j]=H_{ij}-R_iC_j+O(1/m)
\end{equation}
uniformly. For the first product, removing the two fixed indices
changes the overall mean of $H$ by $O(1/m)$. For the second product
start with independent $l\ne i$ and $k\ne j$. Conditioning on all four
indices being distinct discards a fraction
$1-(m-2)(m-3)/(m-1)^2=O(1/m)$. Boundedness gives the error.
Jensen and $D\to0$ imply $\|H-R\otimes C\|_2\to0$, where
$(R\otimes C)_{ij}=R_iC_j$ for $i\ne j$. Thus $\|U\|_2\to0$ as well.

For an array $G$ write
$\nabla G=G_{ij}+G_{kl}-G_{il}-G_{kj}$. On the space of zero row
and column sums, expanding the square and using the replacement
operators gives
\begin{equation}\label{eq:nabla}
 \|\nabla G\|_2^2=
 \left(4+\frac8{m-2}\right)\|G\|_2^2+
 \frac{4(\|G\|_2^2+\ip{G}{G^\top})}{(m-2)(m-3)} .
\end{equation}
In particular $\|\nabla G\|_2\ge2\|G\|_2$ there.
Expanding the determinant using \eqref{eq:decomp} gives
\begin{equation}\label{eq:expand}
 \Delta=\nabla(U-A\otimes B)+E,\qquad
 \|E\|_2\le C\big(\sqrt{X+Y}\|U\|_2+\|U\|_2^2\big).
\end{equation}
The purely additive part of the determinant is
$(A_i-A_k)(B_l-B_j)$. Every error term pairs a $U$ entry with an
$A$, $B$ or $U$ at the opposite corner. In bounding the second
moment we may replace the opposite pair by an independent uniform
ordered pair at cost at most $m(m-1)/((m-2)(m-3))$. In the same way
$\|A\otimes B\|_2\le C(X+Y)$. Since $\|\nabla G\|_2\le4\|G\|_2$
for arbitrary arrays, \eqref{eq:nabla}--\eqref{eq:expand} yield
\[
 2\|U\|_2\le \sqrt D+C(X+Y)+o(1)\|U\|_2 .
\]
Absorption proves \eqref{eq:U}. The absolute error in \eqref{eq:cond}
was used only to establish $\|U\|_2\to0$.
\end{proof}

\section{A lower bound from the two marginals}\label{sec:entropy}

Let $\rho(x)=x\log x-x+1$ with $\rho(0)=1$, and write
$\R=\E[\rho(R_i)+\rho(C_i)]$. The accuracy in the next bound matters
when the two marginal deviations are opposite. In this case the
coefficient of $Y$ in \eqref{eq:Q} must be matched exactly.
Indeed, the leading quadratic contribution of $V$ to $\R$ is $Y$,
whereas \eqref{eq:Q} contains $2t(1-1/m)Y$. This explains why we
keep the correction $-Y/m$ below.

\begin{lemma}\label{lem:entropy}
For the bounded arrays $H$ above,
\begin{equation}\label{eq:entropy}
 \|H\|_{1+t}^2\ge 1+2t\left(
 \R-\frac Ym-C\frac{X+Z_4}m-Ct(X+Z_4+\|U\|_2^2)\right).
\end{equation}
\end{lemma}

\begin{proof}
The tangent line to $v^{2/(1+t)}$ at $v=1$ gives
\[
 \|H\|_{1+t}^2\ge1+2t\,\E\rho_t(H),\qquad
 \rho_t(x)=\frac{x^{1+t}-1-(1+t)(x-1)}{t(1+t)} .
\]
Uniformly on a bounded nonnegative interval,
\[
 \rho_t(x)=\rho(x)+\tfrac t6(x-1)^3+O(t)(x-1)^4.
\]
Indeed $\rho_t''(x)=x^{t-1}$ and near $1$ the difference of fourth
derivatives is $O(t)$. Away from $1$ expand $x^{1+t}$ in $t$ using
boundedness of $x^{1+t}\log^2 x$, with the continuous value at zero.
In $H-1=a+b$ take $a=\alpha(W_i+W_j)+U_{ij}$ and
$b=\beta(V_i-V_j)$. Then $\E b^3=0$ by antisymmetry,
$\E a^2=O(X+\|U\|_2^2)$ and $\E b^4=O(Z_4)$. All terms are bounded,
and $2|ab^2|\le a^2+b^4$, so
\[
 \E\rho_t(H)\ge \E\rho(H)-Ct(X+Z_4+\|U\|_2^2).
\]

View $H$ as a density on distinct ordered pairs. Its two marginal
densities are $R$ and $C$. In \eqref{eq:var} use the positive test
function $(1+\beta(R_i-1))(1+\beta(C_j-1))$. As the two centered
vectors have same-index product of mean $X-Y$, their product on
distinct indices has mean $(Y-X)/(m-1)$. Therefore
\begin{align*}
 \E\rho(H)\ge{}&
 \E\big[R_i\log(1+\beta(R_i-1))+C_i\log(1+\beta(C_i-1))\big]\\
 &-\log\big(1+\beta^2(Y-X)/(m-1)\big).
\end{align*}
Writing $v=x-1$, one has
\begin{align*}
 x\log(1+\beta v)
 &=x\log x-\frac vm-\frac{v^2}{2m^2}
       +\left(\frac1{2m^2}-\frac1{3m^3}\right)v^3+O(v^4/m).
\end{align*}
For $|v|\le1/2$ expand $x\log(1-v/(mx))$ about $v=0$.
For $0<x<1$ this last expression is between zero and $1/m$,
and for bounded $x\ge1$ it is $O(1/m)$. This proves the stated
remainder also away from $1$, including $x=0$ by continuity.

Add the expansions for $v=W_i\pm V_i$. The linear terms average to
zero. The sum of the cubes is $2W_i^3+6W_iV_i^2$, whose absolute
mean is $O(X+Z_4)$, and the fourth powers have the same bound.
Using $\log(1+u)\le u$, the quadratic correction is
\[
 -\frac{X+Y}{m^2}+\frac{\beta^2}{m-1}(X-Y)
 =\frac{m-2}{m^2}X-\frac Ym .
\]
Dropping its nonnegative first term proves \eqref{eq:entropy}.
\end{proof}

\begin{lemma}\label{lem:scalarentropy}
With $X,Y,Z_4$ as in \eqref{eq:WV},
\begin{equation}\label{eq:scalarentropy}
 \R+X-Y\ge c(X+Z_4),\qquad
 \R\ge Y+\frac{Z_4}6-C\sqrt{XZ_4}.
\end{equation}
\end{lemma}

\begin{proof}
For the first estimate consider
$\rho(x)+\rho(y)+(x-1)(y-1)$ for bounded nonnegative $x,y$.
For fixed $x$ it is minimized at $y_0=e^{1-x}$ with value
\[
 h(x)=x\log x-2x+3-e^{1-x}.
\]
We have $h(1)=h'(1)=0$ and $h''(x)=1/x-e^{1-x}\ge0$ for $x>0$,
with equality only at $1$ by $\log x\le x-1$. The leading term of
$h$ at $1$ is $(x-1)^4/24$. Thus on the bounded interval
$h(x)\ge c(x-1)^4$. Also $\rho''(y)=1/y$ gives a uniform positive
lower bound on the curvature up to the larger of the given upper
bound and $e$. By continuity at zero the expression is at least
$c((x-1)^4+(y-y_0)^2)$. As $x+y_0-2=O((x-1)^2)$, this controls
$(x+y-2)^2+(x-y)^4$ by a positive multiple. Take $x=R_i,y=C_i$
and average.

For the second estimate set $u=1+w$ and $|v|\le u$. For $u>0$,
\[
 \rho(u+v)+\rho(u-v)\ge2\rho(u)+v^2/u+v^4/(6u^3).
\]
Indeed the second derivative in $v$ is $2u/(u^2-v^2)$, so one can
integrate the first two terms of its geometric expansion twice and
use continuity at the endpoints. The tangent bounds
$1/u\ge1-w$ and $1/u^3\ge1-3w$ give a lower bound of
$v^2+v^4/6-C|w|v^2$ since $v$ is bounded. This holds also at
$u=v=0$. Put $w=W_i,v=V_i$ and use Cauchy--Schwarz.
\end{proof}

\section{The only remaining scale and the contradiction}\label{sec:end}

\subsection{The scale forced by a strict violation}

Combine \eqref{eq:failure}, \eqref{eq:Q} and \eqref{eq:entropy}.
Since $\beta+1/m=1$ this yields
\begin{equation}\label{eq:compare}
\begin{split}
 0<{}&2t\left[Y-\R+\frac{\alpha\lambda_+}{t}X+
     O\left(\frac{X+Z_4}m\right)+O(t)(X+Z_4+\|U\|_2^2)\right]\\
 &+\frac{2+o(1)}{m^2}\|U\|_2^2-\Gamma .
\end{split}
\end{equation}
Pass to a subsequence so that $mt\to\ell\in[0,1]$. If $\ell>0$,
$\alpha\lambda_+/t\to(\ell-2)/\ell\le-1$. The first inequality in
\eqref{eq:scalarentropy} and $\Gamma\ge c_0D$ bound the right side by
\[
 -ct(X+Z_4)+Cm^{-2}\|U\|_2^2-c_0D.
\]
By \eqref{eq:U}, boundedness and $Y^2\le Z_4$ we have
$\|U\|_2^2\le C(X+Z_4+D)$. As $m^{-2}=o(t)$, absorption contradicts
strict positivity.

Consequently $mt\to0$, so $\lambda_+=-(2+o(1))/m$.
Use the second inequality in \eqref{eq:scalarentropy} and
\[
 2t\sqrt{XZ_4}\le\sqrt{mt}(X/m+t Z_4),\qquad t^2=o(m^{-2}).
\]
Equation~\eqref{eq:compare} gives
\begin{equation}\label{eq:force}
 0<-cX/m-(1/3-o(1))tZ_4+
            (2+o(1))m^{-2}\|U\|_2^2-\Gamma .
\end{equation}
Temporarily use $\Gamma\ge c_0D$ and
$\|U\|_2^2\le C(X^2+Y^2+D)$ from Lemma~\ref{lem:residual}.
Since $X$ is bounded, we may absorb $O((X^2+D)/m^2)$ and obtain
$X/m+tZ_4+D<CY^2/m^2$ for large $m$.
In particular $Y>0$, and \eqref{eq:rates} implies
\begin{equation}\label{eq:scale}
 X=O(Y^2/m),\qquad Z_4=O(Y^2),\qquad
 D=O(Y^2/m^2),\qquad \|U\|_2=O(Y).
\end{equation}

\begin{lemma}\label{lem:rankone}
On this scale,
\begin{equation}\label{eq:rankone}
 \|U+V\otimes V\|_2=o(Y),\qquad \|U\|_2^2\le(1+o(1))Y^2 .
\end{equation}
\end{lemma}

\begin{proof}
Pass to subsequences with $Y$ convergent. If its limit is positive,
\eqref{eq:cond} gives
$\|H-R\otimes C\|_2\le\sqrt D+O(1/m)=o(1)$.
Here $\|W\|_2\to0$, so $R_iC_j=(1+V_i)(1-V_j)+o_{L^2}(1)$.
Comparing with \eqref{eq:decomp} proves the first claim in this case.

If $Y\to0$, \eqref{eq:expand} and \eqref{eq:scale} give
\[
 \|\nabla(U-A\otimes B)\|_2
       =O(Y/m+Y^{3/2}+Y^2)=o(Y).
\]
The row and column means of $A\otimes B$ are both
$-A_iB_i/(m-1)$, of norm $O(Y/m)$ since
$\E A_i^2B_i^2=O(X+Z_4)$. Subtracting their common grand mean and
the additive projections as in \eqref{eq:decomp} costs $O(Y/m)$
in norm and leaves $\nabla$ unchanged. Applying \eqref{eq:nabla}
to the resulting zero row and column sum part gives
$\|U-A\otimes B\|_2=o(Y)$. Also
\[
 \|A\otimes B+V\otimes V\|_2
       =O(X+\sqrt{XY}+Y/m)=o(Y),
\]
by the definitions of $A,B$ and the bound
$\|a\otimes b\|_2^2\le m\|a\|_2^2\|b\|_2^2/(m-1)$ on distinct
ordered pairs. Finally
$\|V\otimes V\|_2^2=(mY^2-Z_4)/(m-1)$ proves the second claim.
\end{proof}

\subsection{Keeping both scalar remainders}

We can now see the precision needed in \eqref{eq:force}. After
division by $tY^2$, the positive term is at most
$(2+o(1))/(m^2t)\le 1-4\epsilon+o(1)$ by \eqref{eq:rankone}
and \eqref{eq:rates}. Since $Z_4\ge Y^2$, the fourth
moment term accounts for at least $1/3$ in the limit. The two
averaging steps in \eqref{eq:two} supply the remaining $2/3$.

\begin{lemma}\label{lem:gamma}
The full difference in \eqref{eq:two}, averaged over the random
rectangle, satisfies
\begin{equation}\label{eq:sharp}
 \liminf_{m\to\infty}\frac{\Gamma}{tY^2}\ge\frac23 .
\end{equation}
\end{lemma}

\begin{proof}
Work on a subsequence approaching the lower limit and arrange
$Y\to y\ge0$. We use two elementary observations about empirical
laws. Four labels sampled with replacement can be coupled to our
sample with discrepancy probability at most $6/m$, by redrawing on
a collision. Also, for a sequence of scalar laws with bounded fourth
moments, we can take a subsequence converging in distribution with
convergence of the first two moments. Indeed the quantile functions on
$(0,1)$ are nondecreasing and bounded on each closed interior interval
by the moment bound. A diagonal subsequence converges at all rational
arguments and hence at continuity points of a limiting nondecreasing
function, a set of full measure. Evaluating at uniform arguments gives
the asserted convergence, with the tails of the first two moments
uniformly negligible. Four independent uniform arguments give four
independent copies in the limit. Throughout the proof, if $v,v'$
are independent copies of a centered variable with finite fourth
moment, we use
\begin{equation}\label{eq:moment}
 \E(v-v')^4=2\E v^4+6(\E v^2)^2\ge8(\E v^2)^2 .
\end{equation}

\paragraph{Positive limiting variance.}
Suppose $y>0$. Take a subsequential limit $v$ of the law of $V_i$
under a uniform index. It has mean zero and second moment $y$.
Since $|V_i|\le1+W_i$ and $X\to0$, we have $|v|\le1$.
Equations~\eqref{eq:decomp} and~\eqref{eq:rankone} give
$H_{ij}=(1+V_i)(1-V_j)+o_{L^2}(1)$. Hence the rectangle converges
jointly in distribution to
\[
 z_*=(x_1y_1,x_1y_2,x_2y_1,x_2y_2),
\]
where $x_1,x_2$ have law $1+v$, $y_1,y_2$ have law $1-v$, and the
four variables are independent.

To estimate $\Gamma/t$ in this limit, observe that
$Q_0(z)-G(z)=(\sqrt{ad}-\sqrt{bc})^2/2\ge0$. On every bounded
nonnegative cube the difference
\begin{equation}\label{eq:first}
 \frac{Q_t(z)-Q_0(z)}t-\frac{M_{2t}(z)^2-G(z)}t
\end{equation}
converges uniformly to a continuous function $\mathcal A(z)$.
In fact the first quotient is polynomial in $t,z$. For positive
entries the second quotient tends locally uniformly to
$2G(z)\operatorname{Var}(\log z)$, with variance for the four
equally weighted entries. This follows by expanding the log mean of
$e^{2t\log z_j}$ through second order. Along any sequence approaching
a tuple with a zero entry, \eqref{eq:pm} bounds the second quotient
by a quantity tending to zero. This proves the extension and uniformity
by compactness.

At the product rectangle both expressions factor exactly,
\[
 Q_t(z_*)=B_t(x_1,x_2)B_t(y_1,y_2),\qquad
 M_{2t}(z_*)^2=M_{2t}(x_1,x_2)^2 M_{2t}(y_1,y_2)^2.
\]
The first identity follows from the independent row and column choices
in the quadratic form. Thus
$\mathcal A(z_*)=y_1y_2 r_0(x_1,x_2)+x_1x_2 r_0(y_1,y_2)$.
Using \eqref{eq:first} as a pointwise lower bound for
$(Q_t(z)-M_{2t}(z)^2)/t$ and taking expectations gives
\begin{align*}
 \liminf \Gamma/t
 &\ge \E\mathcal A(z_*)\\
 &=\E[r_0(1+v,1+v')+r_0(1-v,1-v')]\\
 &\ge \E(v-v')^4/12\ge 2y^2/3 .
\end{align*}
The penultimate bound uses \eqref{eq:rzero} and convexity of $x^{-2}$
at the two denominators $2+v+v',2-v-v'$, whose mean is $2$.
A zero denominator implies $v=v'$, so the inequality still holds.
This proves \eqref{eq:sharp} in this case.

\paragraph{Vanishing variance.}
Suppose $y=0$. By \eqref{eq:scale}, $V_i/\sqrt Y$ has bounded
fourth moment. Pass to a limit $v$ with mean zero and second moment
one. From \eqref{eq:decomp} and~\eqref{eq:scale},
\[
 \frac{H_{ij}-1}{\sqrt Y}=\frac{V_i-V_j}{\sqrt Y}+o_{L^2}(1).
\]
Thus all four entries tend to one in probability, and their rescaled
deviations converge jointly in distribution to the corresponding
differences of four independent copies $v_1,v_2,v_3,v_4$ indexed by
$i,k,j,l$ respectively.

With $A,B,A',B'$ as in \eqref{eq:two}, put
$K_t(u,v)=B_t(\sqrt u,\sqrt v)$. On the segment from $(A^2,B^2)$ to
$((A')^2,(B')^2)$ take $\theta$ to be the minimum of $1/2$ and the
infima of the two partial derivatives of $K_t$. Use $\theta=0$ if
the segment touches a coordinate axis. The derivatives are
nonnegative, and both tend to $1/2$ as $t\to0$ and $(u,v)\to(1,1)$.
Consequently $\theta\to1/2$ in probability. Integrating on the segment
in the middle comparison of \eqref{eq:two} and keeping also its last
comparison gives
\[
 \frac{Q_t(z)-M_{2t}(z)^2}{t}
 \ge r_t(A,B)+\theta\,[r_t(a,b)+r_t(c,d)] .
\]
When the segment touches an axis the same inequality follows from
monotonicity. The two partial derivatives of $M_{2t}$ near $(1,1)$
extend continuously to $t=0$ and equal $1/2$ at $(1,1)$. Hence
\[
 \frac1{\sqrt Y}(A-B,a-b,c-d)
 \ \longrightarrow\ (v_1-v_2,v_4-v_3,v_4-v_3)
 \quad\text{in distribution}.
\]
Indeed the linear part of each pair mean is the arithmetic average
of its deviations and the normalized deviations are tight. By
\eqref{eq:rfour}, the right side of the preceding remainder bound
divided by $Y^2$ converges in distribution to
$[(v_1-v_2)^4+(v_4-v_3)^4]/24$.
For nonnegative random variables $X_m\to X$ in distribution we have
$\liminf\E X_m\ge\E X$, by truncation at a fixed height followed by
monotone convergence. Equation~\eqref{eq:moment} now gives
\[
 \liminf \Gamma/(tY^2)\ge 2\E(v-v')^4/24\ge2/3 .
\]
No convergence of fourth moments is required.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:rect}]
In \eqref{eq:force} drop the negative $X$ term and divide by $tY^2$.
By \eqref{eq:rates}, \eqref{eq:rankone}, \eqref{eq:sharp} and
$Z_4\ge Y^2$, the upper limit of the right side is at most
\[
 -\frac13+2\left(\frac12-2\epsilon\right)-\frac23=-4\epsilon<0 .
\]
This contradicts \eqref{eq:force} and proves the second assertion.
The first and third were proved in Section~\ref{sec:local}. The
reduction of Section~\ref{sec:path} therefore gives
Theorem~\ref{thm:main}.
\end{proof}

\appendix
\section{A family of symmetric edge rates}\label{sec:weighted}

The proof for unit rates gives a little more than the individual
exponents in \eqref{eq:exponents}. For the very same $N$, whenever
$n\ge N$ and $m=n+2-2j\ge4$, inequality \eqref{eq:orientation} holds
for \emph{every} $p\in[p_0(m),p_{m,n}]$. This follows because each
of the two intervals used in Section~\ref{sec:path} starts at $p_0(m)$.

\begin{proposition}\label{prop:weights}
Give edge $i$ rate $w_i>0$ on both sides of the entropy comparison,
multiplying its energy by $w_i$. Put $w_0=w_n=0$ and assume
$w_i=w_{n-i}$. Suppose on $1\le i\le \lfloor n/2\rfloor$ that $w_i$
is nondecreasing and $q_i=2w_i-w_{i-1}-w_{i+1}$ is nonincreasing.
For all $n\ge N$ the two optimal constants equal
\[
 \lambda_w=\min_{\sum u_i=0,\ u\ne0}
       \frac{\sum_{i<n}w_i(u_i-u_{i+1})^2}{2\sum_{i\le n}u_i^2}.
\]
In particular the same $N$ works for every $w_i=[i(n-i)]^\gamma$,
$0\le\gamma\le1$.
\end{proposition}

\begin{proof}
Let $(Bu)_i=\sqrt{w_i}(u_i-u_{i+1})$. The smallest eigenvalue of
$BB^\top$ is the smallest positive eigenvalue $2\lambda_w$ of
$B^\top B$, since $B$ has full row rank and the two maps $B,B^\top$
transfer eigenvectors for nonzero eigenvalues. The tridiagonal
matrix $BB^\top$ has strictly negative adjacent off-diagonal entries.
Thus taking absolute values decreases or preserves the Rayleigh quotient.
A zero in a nonnegative minimizing eigenvector would propagate to every
entry by its equation. The recurrence determines the vector from its
first entry, so the eigenvalue is simple. By reflection symmetry take a
strictly positive symmetric eigenvector $v$. For $u=B^\top v/(2\lambda_w)$
the differences $d_i=u_i-u_{i+1}=v_i/\sqrt{w_i}$ are positive and
symmetric, while $u_i=-u_{n+1-i}$. Put $g_i=w_i d_i$, $g_0=g_n=0$.
Then
\[
 g_i-g_{i-1}=2\lambda_w u_i,\qquad
 2g_i-g_{i-1}-g_{i+1}=2\lambda_w d_i .
\]

Let $\phi_i=\sin(\pi i/n)$ and form the differences
\[
 T_i=w_iw_{i+1}(d_{i+1}-d_i),\qquad
 S_i=g_{i+1}\phi_i-g_i\phi_{i+1}\quad(1\le i\le n-2),
\]
both extended by zero at $0,n-1$. The equations above give
\begin{align*}
 T_i-T_{i-1}&=w_i(q_i-2\lambda_w)d_i,\\
 S_i-S_{i-1}&=2(1-\cos(\pi/n)-\lambda_w/w_i)g_i\phi_i .
\end{align*}
Both increment sequences are symmetric and sum to zero. On the first
half the signs of the first sequence can change only from positive to
negative, so its partial sums there up to $i<\lfloor n/2\rfloor$ are
nonnegative. Indeed if $n$ is odd the first half sums to zero. If
$n$ is even the central increment is nonpositive, since otherwise
all increments would be positive, so the sum preceding the center is
nonnegative. Reversing signs gives the opposite conclusion for the
second sequence. Thus toward the center $d_i$ is nondecreasing,
whereas $g_i/\phi_i$ and hence $d_i/\phi_i$ are nonincreasing.
By symmetry,
\[
 \frac{m-1}{2}\le
 \frac{u_j}{d_j}=\frac12\sum_{i=j}^{n-j}\frac{d_i}{d_j}
 \le\frac12\sum_{i=j}^{n-j}\frac{\phi_i}{\phi_j}=p_{m,n} .
\]
The last equality follows by telescoping differences of the cosine
mode in \eqref{eq:cos}, proportional to $\phi_i$.

Now use \eqref{eq:orientation} at $p=u_j/d_j$ and multiply the
corresponding inequality \eqref{eq:tel} by $w_j=w_{n-j}$.
Its two numerators are $g_j$ in place of $\Delta_j$.
At the innermost pair $L=\lfloor n/2\rfloor$,
$g_L/(2u_L)$ equals $w_L$ for even $n$ and
$w_L/2$ for odd $n$. Thus the same final step applies and the net
coefficient of $A_j$ is $(g_j-g_{j-1})/(2u_j)=\lambda_w$.
The single-label test of Section~\ref{sec:path} with this $u$ gives
the matching upper bounds.

Finally, for $0<\gamma<1$ let $w(x)=f(x)^\gamma$ with $f=x(n-x)$.
On $0<x\le n/2$ we have $w'\ge0$, $w''\le0$ and
\[
 w'''=\gamma(\gamma-1)(\gamma-2) f^{\gamma-3}(f')^3+
           3\gamma(\gamma-1) f^{\gamma-2} f'f''\ge0.
\]
The function $-w''$ is symmetric and decreases toward the center.
The same holds for
$q_i=\int_0^1\int_{i-s}^{i+s} -w''(x)\,\dd x\,\dd s$,
since each interval integral decreases as its midpoint approaches the
center. At an endpoint the identity follows by integrating first up to
$s=r<1$, obtaining $2w(i)-w(i-r)-w(i+r)$, and passing to $r=1$ by
monotone convergence. For $\gamma=0$ the $q_i$ are one at the two outside edges and zero
elsewhere for $n\ge3$, and for $\gamma=1$ they are all two.
\end{proof}

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs and drafted this
manuscript. No independent human peer review is claimed.

\end{document}